\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\hypersetup{pdftitle={Three-generated matrix algebras containing a four-regular element},pdfauthor={Yan-cheng Lin}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\PaperAuthors}{Yan-cheng Lin\thanks{\AuthorResearchContext}\\[4pt]
{\small Current affiliation:}\\
{\small Department of Medical Oncology}\\
{\small Lu'an Hospital of Traditional Chinese Medicine}\\
{\small Affiliated to Anhui University of Chinese Medicine}\\
{\small Lu'an, China}\\[3pt]
{\small ORCID: \href{https://orcid.org/0009-0000-8474-1268}{0009-0000-8474-1268}}\\
{\small \href{mailto:lin522026298@outlook.com}{\texttt{lin522026298@outlook.com}}}}
\newcommand{\PaperDate}{14 November 2026}
\newcommand{\AuthorResponsibility}{The author is responsible for the mathematical statements and the released proof companion.}
\newcommand{\AuthorResearchContext}{The author conducted this research independently.}
\newcommand{\PaperDOI}{10.5281/zenodo.24242097}

\title{Three-generated matrix algebras containing a four-regular element}
\author{\PaperAuthors}
\date{\PaperDate}
\begin{document}
\maketitle
\begin{center}\small DOI: \href{https://doi.org/\PaperDOI}{\texttt{\PaperDOI}}\end{center}

\begin{abstract}
Let $A,B,C$ be pairwise commuting complex $n\times n$ matrices.
We prove that $\dim_{\C}\C[A,B,C]\leq n$ whenever this algebra contains
an element whose eigenspaces all have dimension at most four.
The eigenvalues and Jordan block lengths are arbitrary.
The proof reduces to commuting nilpotent operators, studies the top
and socle of a minimal counterexample, and uses a canonical-module
minor identity to bound an extension with a curvilinear quotient.
A change of generators then treats a four-regular element anywhere
in the generated algebra.
The matrix theorem is verified in Lean.
\end{abstract}

\section{Introduction}

The three-matrix analogue of Gerstenhaber's theorem asks whether
\[
 \dim_{\C}\C[A,B,C]\leq n
\]
for every pairwise commuting triple of complex $n\times n$ matrices.
Here $\C[A,B,C]$ denotes the unital generated algebra.
The problem can also be phrased in terms of the minimum dimension
of a faithful module over a three-generated commutative Artinian
algebra; see Bergman~\cite{Bergman13,Bergman15}.
The general problem remains open. Luo, Song and Zeng~\cite{LSZ26}
give the general upper bound $2n-2$ for $n\geq2$.

For an endomorphism $T$ of a complex vector space, call $T$
\emph{four-regular} if
\[
 \dim_{\C}\ker(T-\lambda I)\leq4
 \qquad\text{for every }\lambda\in\C.
\]
Equivalently, its Jordan form has at most four blocks at each
eigenvalue. We prove the following theorem.

\begin{theorem}\label{thm:main}
Let $V$ be a finite-dimensional complex vector space, and let
$A,B,C\in\operatorname{End}_{\C}(V)$ commute pairwise.
If $\C[A,B,C]$ contains a four-regular element, then
\[
 \dim_{\C}\C[A,B,C]\leq\dim_{\C}V.
\]
\end{theorem}

The element may be any polynomial in $A,B,C$.
The bound is sharp: take $A$ to be a single nilpotent Jordan block
and $B=C=0$.

The known three-regular cases and several four-block configurations
are treated by \v{S}ivic~\cite{SivicII,SivicIII}; further module
criteria appear in Rajchgot and Satriano~\cite{RS18}.
Llopis Vidal~\cite[Corollary~3.16]{LV20} treats four nilpotent
blocks of size two through the first jet of the commuting-pair scheme.
Bergman~\cite[pp.~6--7]{Bergman13} discusses O'Meara's expectation
for four-regular algebras. Holbrook and O'Meara~\cite{HO15}
describe the relevant block structures and the remaining
four-regular boundary. Theorem~\ref{thm:main} allows four
Jordan blocks of arbitrary lengths at each eigenvalue.

The main step concerns commuting nilpotent endomorphisms $t,b,c$
of a finite-dimensional vector space $M$ over an infinite field $k$
of characteristic zero. We prove that $\dim_k\ker t\leq4$ implies
$\dim_k k[t,b,c]\leq\dim_k M$.
A minimal counterexample would have a two-dimensional top and socle.
The quotient $M/tM$ then has two possible forms. In one case,
a cyclic submodule of maximal dimension has a curvilinear quotient, and
a canonical-module minor identity gives the dimension bound.
In the other, the annihilator of $t$ embeds in a two-by-two
matrix space over $k[b]/(b^2)$; the submodule and quotient
bounds imposed by minimality are incompatible.
Section~\ref{sec:global} passes from this local theorem to
Theorem~\ref{thm:main}.

\section{The local nilpotent theorem}\label{sec:local}

Let $k$ be an infinite field of characteristic zero. All lengths in
this section are dimensions over $k$. For a finite-dimensional local
$k$-algebra $A$, with residue field $k$ and maximal ideal
$\mathfrak m$, write
\[
 \operatorname{top}M=M/\mathfrak mM,
 \qquad \operatorname{soc}M=0:_M\mathfrak m,
 \qquad \operatorname{type}A=\dim_k\operatorname{soc}A.
\]
The action algebra is the image of the unital representation in
$\operatorname{End}_k(M)$. Write $D_k N=\operatorname{Hom}_k(N,k)$,
with action $(a\varphi)(m)=\varphi(am)$, and put
$M[t]=\ker(t:M\to M)$.

\begin{theorem}[Local nilpotent bound]\label{thm:local} Let $t,b,c$ be commuting nilpotent endomorphisms of a
finite-dimensional $k$-space $M$. If
\[
                         \dim_k\ker t\leq4,
\]
then
\[
                         \dim_k k[t,b,c]\leq\dim_k M.
\]
\end{theorem}

We use the ideal-quotient lemma of Section~\ref{sec:ideal}
and the curvilinear extension theorem of Section~\ref{sec:canonical}.
The first applies to quotients of the ideal $(X,Y)$ in $k[X,Y,Z]$.
The second applies to a module containing a type-two cyclic
submodule with quotient $k[t]/(t^q)$, subject to the stated
annihilator containment.

\subsection{A minimal counterexample and its socle action}

\paragraph{Proof of Theorem~\ref{thm:local}.}
Suppose the theorem fails, and choose a counterexample of smallest
length $n$, within the class of all nilpotent commuting triples with
first kernel of dimension at most four. Set
\[
 A=k[t,b,c]\subseteq\operatorname{End}_k(M),\quad
 \dim_k A=n+e,\quad e\geq1.
\]
The action is faithful. The ideal $\mathfrak m=(t,b,c)A$ is nilpotent,
and $A/\mathfrak m=k$, so $A$ is local. Every proper submodule and
every nonzero proper quotient retains the original three operators and
is shorter. Submodules retain the kernel bound by inclusion of their
$t$-kernels. For a quotient $Q$,
$Q/tQ$ is a quotient of $M/tM$, and
$\dim\ker(t|Q)=\dim Q/tQ$. Thus the same kernel bound holds for
quotients as well. Minimality consequently applies to their image algebras, even when their action is no longer faithful as an
$A$-action.

Put
\[
 U=\operatorname{top}M,\quad V=\operatorname{soc}M,
 \quad a=\dim U,\quad s=\dim V,\quad r=\dim M/tM=\dim\ker t.
\]
Both $a,s$ are positive, and $a,s\leq r\leq4$. Finite duality, with
positive action $(\alpha\varphi)(m)=\varphi(\alpha m)$, preserves the
annihilator, length and first-kernel dimension, and interchanges $a$
and $s$. We may therefore arrange $a\leq s$.

Multiplication gives an injective map
\[
 \operatorname{soc}A\longrightarrow\operatorname{Hom}_k(U,V).
                                                               \tag{LF.4}
\]
Indeed, a socle element kills $\mathfrak mM$, has image in $V$, and
is zero if it kills $M$, by faithfulness. Denote its image by
$\mathcal T$.

For a nonzero functional $\phi\in U^*$, the inverse image $M_\phi$
of $\ker\phi$ is a submodule of codimension one. An element
annihilating $M_\phi$ kills $\mathfrak mM$; hence its product with
$\mathfrak m$ acts as zero on $M$, and faithfulness puts it in
$\operatorname{soc}A$. Consequently
\[
 \operatorname{Ann}_A M_\phi
 \simeq\{v\in V:v\otimes\phi\in\mathcal T\}.        \tag{LF.5}
\]
Minimality on $M_\phi$ says that its image algebra has length
at most $n-1$. Therefore the space in (LF.5) has dimension at least
$e+1$.

Similarly, for $0\ne v\in V$, the line $kv$ is a submodule.
If $gM\subseteq kv$, then $\mathfrak m gM=0$, so $g$ is in the
algebra socle. Thus
\[
 \operatorname{Ann}_A(M/kv)
 \simeq\{\phi\in U^*:v\otimes\phi\in\mathcal T\},    \tag{LF.6}
\]
and this space also has dimension at least $e+1$.

We recall the finite linear-algebra estimate needed to combine these
two families. If $\Gamma:E\times F\to W$ is bilinear, its
values span $W$, and its slices $\Gamma(e,-)$ and $\Gamma(-,f)$ have ranks at most
$p,q$, respectively, then
\[
                            \dim W\leq pq.         \tag{LF.7}
\]
Here is a proof. Choose a first slice $f=\Gamma(e_0,-)$ of maximum
rank $p_0\leq p$, and choose $v_1,\ldots,v_{p_0}$ whose images form
a basis of $\operatorname{im}f$. The maximum-rank pencil lemma gives
$\Gamma(e,\ker f)\subseteq\operatorname{im}f$ for all $e$. To see
that lemma, put $f$ in the block form
$\left(\begin{smallmatrix}I&0\\0&0\end{smallmatrix}\right)$: a nonzero entry of
the kernel-to-cokernel block of another map would give a nonzero
coefficient of the pencil parameter in an appropriate one-larger minor of the
pencil, contradicting maximality over the infinite field. It follows
that every value of $\Gamma$ lies in
$\sum_i\Gamma(E,v_i)$: subtract a linear combination of the $v_i$
to reduce any second argument to $\ker f$, and note that
$\operatorname{im}f$ is already in this sum. The sum has dimension at
most $p_0q$, proving (LF.7).

Apply (LF.7) to the quotient map
\[
 V\times U^*\longrightarrow
       \operatorname{Hom}_k(U,V)/\mathcal T,
          \qquad(v,\phi)\longmapsto[v\otimes\phi].
\]
The rank-one operators span the target. With $d=e+1$, (LF.5)--(LF.6)
give the two slice-rank bounds $a-d$ and $s-d$. In particular
\[
 d\leq a,s,
 \qquad d(a+s-d)\leq\operatorname{type}A\leq as.     \tag{LF.8}
\]
Since $d\geq2$ and $d\leq a,s$, this also gives
\[
                2(a+s-2)\leq\operatorname{type}A.   \tag{LF.9}
\]
For example, the difference between the left sides of (LF.8) and
(LF.9) is $(d-2)(a+s-d-2)\geq0$.

\subsection{Fitting bounds for $H=M/tM$}

To distinguish the source from the image algebra, let
$S_0=k[T,B,C]\twoheadrightarrow A$ send the variables to $t,b,c$, and
put $I=\ker(S_0\to A)=\operatorname{Ann}_{S_0}M$.
Let $H=M/tM$, viewed over $R=S_0/(T)=k[B,C]$. In formulas for ideals
of $R$ we write $b,c$ for its formal variables as well. Its support is
$\mathfrak n=(b,c)$. Put
\[
                   \mu=\dim_k A/tA.
\]
The ordinary zeroth Fitting ideal supplies
\[
 \operatorname{Fitt}_0^R(H)
   \subseteq\overline I:=(I+(T))/(T),
 \qquad
 \operatorname{type}A\leq\mu
       \leq\dim_k R/\operatorname{Fitt}_0^R(H).     \tag{LF.10}
\]
Here $R/\overline I$ is the quotient algebra $A/tA$.
For completeness, the first containment follows by reducing any free
$S_0$-presentation of $M$ modulo $T$. Each maximal minor of a relation
matrix annihilates all its module generators: multiply the selected
square relation matrix by its adjugate. This proves the ordinary
Fitting-annihilator containment before reduction and hence after
base change. Finally $\operatorname{soc}A\subseteq\operatorname{Ann}_A(t)$,
and multiplication by $t$ on $A$ gives
$\dim\operatorname{Ann}_A(t)=\dim A/tA=\mu$.

The top of $H$ is $U$. For top dimension at least three and
$\dim_k H\leq4$, the following list is exhaustive up to a linear
change of $b,c$. The table gives the zeroth Fitting ideals and
their colengths.

\begin{center}
\begin{tabular}{@{}cllr@{}}
\hline
Top dimension & $H$ & $\operatorname{Fitt}_0(H)$ & Colength\\
\hline
$4$ & $k^4$ & $\mathfrak n^4$ & $10$\\
$3$ & $k^3$ & $\mathfrak n^3$ & $6$\\
$3$ & $\omega_Q\oplus k$, $Q=R/\mathfrak n^2$ & $\mathfrak n^3$ & $6$\\
$3$ & $D\oplus k^2$, $D=R/(c,b^2)$ & $(c,b^2)\mathfrak n^2$ & $7$\\
\hline
\end{tabular}
\end{center}

Here $\omega_Q=D_kQ$. To prove exhaustiveness, only the length-four,
top-three case needs discussion. Its radical has dimension one and is
killed by $\mathfrak n$. Multiplication by $b,c$ on the
three-dimensional top is therefore a pair of row forms with the same
one-dimensional target. If the forms are independent, suitable top
bases give the canonical length-three module $\omega_Q$ and one
simple summand. If they are proportional, a linear coordinate change
makes $c$ zero and gives a single length-two $b$-chain and two
simple summands. This is a module decomposition, because all
products of two radical operators vanish. The Fitting ideals follow
from direct sums and presentations: $\operatorname{Fitt}_0(k)=\mathfrak n$,
$\operatorname{Fitt}_0(D)=(c,b^2)$, and
$\operatorname{Fitt}_0(\omega_Q)=\mathfrak n^2$. The last equality is
given by the two-by-three presentation with columns
$(c,0),(0,b),(b,-c)$. In the last row of the table the surviving
monomials are $1,b,c,b^2,bc,c^2,b^3$, giving colength seven.

For top dimension two consider the ranks of tensors in the initial relation space. Choose lifts $u,v$ of a
top basis. The initial relation space is
\[
 \mathcal R_1=\ker\bigl[
  (\mathfrak n/\mathfrak n^2)\otimes\operatorname{top}H
          \longrightarrow\mathfrak nH/\mathfrak n^2H\bigr].
                                                               \tag{LF.11}
\]
Its dimension is at least $4-(\dim H-2)\geq2$.

If $\mathcal R_1$ contains a rank-two tensor, write its coefficient
forms as $F_1,G_1$; they are independent linear forms in $b,c$.
Their relation in $H$ has error in $\mathfrak n^2H$. Since $u,v$
generate $H$, subtract $f_2u+g_2v$ with
$f_2,g_2\in\mathfrak n^2$. Lifting the resulting relation in $H$
to $M$ leaves a $t$-multiple, which can be written
$t(pu+qv)$, since $u,v$ generate $M$. Hence
\[
       (F_1-f_2-tp)u+(G_1-g_2-tq)v=0.             \tag{LF.12}
\]
Put $F=F_1-f_2-tp$, $G=G_1-g_2-tq$ in the algebra $A$.
Their classes together with $t$ span the same cotangent space
$\mathfrak m/\mathfrak m^2$ as $t,b,c$: the transverse coefficient
matrix is nonsingular, $f_2,g_2$ disappear, and $tp,tq$ only change
the coefficient of $t$. These classes span the cotangent space, whose dimension may be less than three. Nilpotent Nakayama gives
$A=k[F,G,t]$. Explicitly, the span assertion implies that the new
ideal generates $\mathfrak m/\mathfrak m^2$, hence generates
$\mathfrak m$ by iterating modulo its nilpotent powers; splitting
coefficients into their scalar and radical parts then shows that the
new elements generate the algebra.

Use the new polynomial source $S'=k[X,Y,Z]$ acting by $F,G,t$. Its ideal $P=(X,Y)$ maps onto $M$ by
$X\mapsto v$, $Y\mapsto-u$. This is well defined: the syzygies of
$X,Y$ are generated by $(Y,-X)$, whose image is zero by (LF.12).
The kernel is an ideal $N\subseteq P$. Thus $M\simeq P/N$, its
action algebra is $S'/(N:P)=A$, and the ideal-quotient lemma rules out a
counterexample.

It remains to describe $\mathcal R_1$ when it has no rank-two tensor.
A subspace of two-by-two matrices of rank at most one has dimension
at most two and has a common factor. Here is the elementary reason.
If two rank-one tensors have independent image vectors and independent
functionals, their sum has rank two. Fixing one nonzero tensor, either
all images are in its image line, or one independent image forces all
functionals into its functional line. Each such space has dimension
at most two. In (LF.11) equality must hold. It follows that
$\dim\mathfrak nH/\mathfrak n^2H=2$; since the whole length is at
most four, in fact
\[
                   \dim H=4,\qquad\mathfrak n^2H=0.
\]
The two common-factor alternatives are exactly
\[
               H=D^2\quad\hbox{or}\quad H=Q\oplus k,
 \qquad D=R/(c,b^2),\quad Q=R/\mathfrak n^2,        \tag{LF.13}
\]
after a linear change of transverse coordinates in the first case.
A common variable factor kills both generators and the other variable
identifies the two-dimensional top with the radical, giving $D^2$.
A common generator factor makes one generator simple, while the other
has two independent radical images, giving $Q\oplus k$. These basis
descriptions prove the module isomorphisms. The rank-two relation case and (LF.13) therefore exhaust the
possibilities. In particular, the rank-two relation argument excludes
heads of length at most three. In both cases of (LF.13) the Fitting colength is six:
\[
 \operatorname{Fitt}_0(D^2)=(c,b^2)^2,
 \qquad \operatorname{Fitt}_0(Q\oplus k)=\mathfrak n^3.       \tag{LF.14}
\]

\subsection{Reduction to top and socle dimension two}

By (LF.8), $a,s\geq2$. If $a=4$, then also $s=4$, and
(LF.9) requires type at least twelve, contrary to the first table
row and (LF.10). If $a=3$, the same bound requires type at least
eight, contrary to the remaining table rows. Therefore $a=2$.
The preceding head argument gives $r=4$, (LF.13), and $\mu\leq6$.
Now $e+1\leq a=2$ forces $e=1$. Equations (LF.8) and (LF.4) give
\[
 \operatorname{type}A=2s,\qquad
 \operatorname{soc}A\simeq\operatorname{Hom}_k(k^2,\operatorname{soc}M),
 \qquad s\in\{2,3\}.                               \tag{LF.15}
\]
The isomorphism is the socle action.

We exclude $s=3$ by considering a proper submodule or quotient. In this case
$\operatorname{type}A=\mu=6$, so
$\operatorname{Ann}_A(t)=\operatorname{soc}A$.
If $H=Q\oplus k$, let $P\subset M$ be the inverse image of its
simple summand. It has length $n-3$ and contains $tM$. Any element
annihilating $P$ therefore kills $tM$; faithfulness gives $gt=0$,
so it lies in the algebra socle. It annihilates $P$ exactly when
its full socle matrix kills that one top line. Hence
$\dim\operatorname{Ann}_A P=3$. Its action image has length
$n+1-3=n-2>\dim P$, a shorter counterexample.

Suppose instead that $H=D^2$. The dual head
$D_k M/tD_k M\simeq D_k(M[t])$ has length four and top dimension three. The table
leaves $\omega_Q\oplus k$ or $D'\oplus k^2$, where
$D'=R/(c',(b')^2)$ for suitable linear coordinates $b',c'$. In the first case its
Fitting ideal is $\mathfrak n^3$; this ideal is invariant under
linear changes of $b,c$. Combined with the original head's
$(c^2,b^2c,b^4)$, it bounds $\mu$ by the colength of
$(c^2,b^2c,b^3)$, namely five, a contradiction. In the second case
$W=M[t]\simeq D'\oplus k^2$, since the coefficient-of-$b'$ pairing
identifies $D'$ with its positive dual. Take its
cyclic summand $L=D'$, of length two and socle dimension one.
If $g$ annihilates $M/L$, then $gM\subseteq L\subseteq M[t]$,
so $gt=0$ and $g\in\operatorname{soc}A$. Its image is therefore in
$\operatorname{soc}L$. Full socle action gives annihilator dimension
exactly two. The quotient has length $n-2$ and image algebra length
$n-1$, again contradicting minimality. Applying the argument to the dual module gives the corresponding
dual case.

We have reached
\[
 a=s=2,\quad e=1,\quad\operatorname{type}A=4,
 \quad\operatorname{soc}A=\operatorname{Hom}_k(\operatorname{top}M,
                                              \operatorname{soc}M).
                                                               \tag{LF.16}
\]
Both the original and the dual heads satisfy (LF.13).

\subsection{The case $H=Q\oplus k$}

Assume that $H=Q\oplus k$. Choose $u\in M$ so that $\dim_k Au$ is maximal and its
coefficient on the $Q$-generator of $H$ is nonzero. The two requirements are nonempty open conditions on the same
affine space: the first is the nonvanishing of a maximal evaluation
minor, and the second is the nonvanishing of a linear coordinate.
Their intersection has a $k$-point because $k$ is infinite.

For every $u$ with nonzero top, (LF.16) gives
$\operatorname{soc}A\,u=\operatorname{soc}M$. Thus $Au$ contains
the whole socle, and
\[
           R_0=A/\operatorname{Ann}_A(u)\simeq Au
                     \quad\hbox{has type two}.     \tag{LF.17}
\]
Indeed, the socle of the submodule $Au$ is exactly
$Au\cap\operatorname{soc}M=\operatorname{soc}M$.

Maximum cyclic length supplies the needed annihilator nesting. Apply
the maximum-rank pencil lemma to the evaluation maps
$A\to M$, $a\mapsto au$ and $a\mapsto av$, for arbitrary $v$.
It gives
\[
             \operatorname{Ann}_A(u)M\subseteq Au.
                                                               \tag{LF.18}
\]
Consequently the preimage of $\operatorname{Ann}_A(u)$ in the
polynomial source kills $M/Au$.

The image of $u$ generates a length-three cyclic submodule in the
head $Q\oplus k$: its $Q$-component is a unit. Hence, for
$N=M/Au$,
\[
                            \dim N/tN=1.
\]
Nilpotent Nakayama over $k[t]$ now gives an isomorphism
$N\simeq k[t]/(t^q)$, with $q\geq1$. The quotient is nonzero since
$M$ has two minimal generators. Operators commuting with the cyclic
$t$-action are multiplication by polynomials in $t$. Subtract
these polynomials from $b,c$ on this same source, making both act
as zero on $N$; their constants are zero by nilpotence. This change
preserves the generated algebra and fixes $t$ and $Au$.

We therefore have precisely the extension and annihilator
nesting of Theorem~\ref{thm:extension}, with the type-two parent (LF.17). Its dimension bound
contradicts $\dim A=n+1$. If $D_k M/tD_k M$ has this form, apply the argument to $D_k M$. Duality
preserves dimension, the action algebra and the kernel dimension of $t$.
It remains to consider the case in which both quotients have the form $D^2$.

\subsection{The case $H=D^2$ and $M[t]=D^2$}

The argument uses the entire ideal $K=\operatorname{Ann}_A(t)$,
not just the four-dimensional algebra socle. First, minimality gives
\[
                              \mu\geq r+e=5.        \tag{LF.19}
\]
In fact $\operatorname{Ann}_A(tM)=\operatorname{Ann}_A(t)$ by
faithfulness. Its dimension is $\mu$. Minimality applied
to the submodule $tM$, of dimension $n-r$, gives
$n+e-\mu\leq n-r$. The submodule is proper; the same calculation
also covers $tM=0$. Thus $5\leq\mu\leq6$.

The two $D^2$ quotients may initially have different annihilating
linear forms. Their Fitting ideals contain the squares of those forms. If
the forms are independent, their squares have quotient colength four,
contradicting (LF.19). They therefore align. After changing transverse
coordinates and independently normalizing the two chain bases we have
module identifications for the same $b,c$:
\[
            H=M/tM=D^2,\quad W=M[t]=D^2,
                   \qquad D=k[b]/(b^2),\quad cH=cW=0.           \tag{LF.20}
\]
On $W$, this follows by dualizing the $D^2$ decomposition for
$D_k M/tD_k M$; the length-two module is self-dual. Choose the bases of $H$ and $W$ independently.

Each element of $K$ kills $tM$ and has image in $W$. The map
\[
 K\longrightarrow\operatorname{Hom}_R(H,W)
                       =\operatorname{Mat}_2(D)                \tag{LF.21}
\]
is injective by faithfulness. In these coordinates (LF.16) says that
its socle subspace is exactly $b\operatorname{Mat}_2(k)$. Reduction
modulo $b$ therefore gives a subspace
\[
 \overline{K}\subseteq\operatorname{Mat}_2(k),\qquad
             \dim\overline{K}=\mu-4\leq2,                         \tag{LF.22}
\]
and $K$ is the full inverse image of $\overline{K}$: the entire kernel $b\operatorname{Mat}_2(k)$ is contained in the image. Its reduction kernel is exactly the algebra
socle, because a map in (LF.21) with zero reduction has image in
$bW=\operatorname{soc}M$; faithfulness then puts its scalar in
$\operatorname{soc}A$. 

Call a vector in $D^2$ primitive if its reduction modulo $b$ is nonzero.
Write each matrix over $D$ as $Y+bZ$, where $Y,Z\in\operatorname{Mat}_2(k)$.
For every primitive $v=v_0+bv_1\in W=D^2$, the cyclic submodule
$L_v=Dv$ is a submodule, of length two. Its quotient
annihilator consists exactly of the elements of $K$ whose maps in
(LF.21) have image in $L_v$. For a fixed reduced matrix
$Y=v_0\alpha$, the permitted tail matrices are
$Z=v_1\alpha+v_0\beta$, with the row $\beta$ arbitrary. Thus the
tail fiber has dimension two, and
\[
 \dim\operatorname{Ann}_A(M/L_v)
     =2+\dim\{Y\in\overline{K}:\operatorname{im}Y\subseteq kv_0\}.
                                                               \tag{LF.23}
\]
The full inverse-image description in (LF.22) makes this condition sufficient. Minimality on the length-$n-2$
quotient forces the left side to be at least three. Hence every
nonzero target vector $v_0$ has a nonzero image-line fiber in
$\overline{K}$.

For every primitive $w=w_0+bw_1\in H=D^2$, let $P_w\subset M$ be
the inverse image of $Dw$. It has codimension two and
contains $tM$. Its annihilator is in $K$ and has the exact formula
\[
 \dim\operatorname{Ann}_A(P_w)
          =2+\dim\{Y\in\overline{K}:Yw_0=0\}.         \tag{LF.24}
\]
Indeed, the remaining tail equation is $Zw_0=-Yw_1$. For every
nonzero $w_0$, evaluation on $w_0$ from all two-by-two matrices
is surjective, with a two-dimensional kernel; all these tails belong
to $K$. Minimality on $P_w$, also of length $n-2$,
again makes (LF.24) at least three.

The two requirements on the at-most-two-dimensional space
$\overline{K}$ are incompatible. Choose nonzero matrices in the
image-line fibers of the two coordinate vectors. They have the form
$e_1\alpha$ and $e_2\beta$, are independent, and therefore span
$\overline{K}$. A nonzero matrix in the fiber of $e_1+e_2$ is a
linear combination whose two rows coincide; both coefficients are
nonzero, so $\alpha,\beta$ are proportional. Consequently
$\overline{K}=k^2\otimes k\phi$ for a nonzero functional $\phi$.
For $w_0$ with $\phi(w_0)\ne0$, evaluation
$\overline{K}\to k^2$, $Y\mapsto Yw_0$, is injective. Its kernel
fiber is zero, contradicting (LF.24).

This contradiction proves the theorem.\hfill$\square$

\section{Canonical annihilator minors}\label{sec:canonical}

Let \(k\) be a field of characteristic zero and put

\[
S=k[x_0,x_1,x_2].
\]

For a finite-dimensional \(k\)-vector space \(V\), write

\[
D_kV=\operatorname{Hom}_k(V,k).
\]

If \(V\) is an \(S\)-module, its dual has the positive multiplication action

\[
(f\varphi)(v)=\varphi(fv).
\tag{CM.1}
\]

In particular this is an action by commuting transposes, with no minus sign.
All lengths below are dimensions over $k$. Every symmetric square is the
ordinary quotient of the tensor square by \(v\otimes w-w\otimes v\).

\subsection{The minor identity}

\begin{theorem}[Canonical annihilator minors]\label{thm:minors} Let \(q:S\twoheadrightarrow R\) be a surjective
\(k\)-algebra map, where \(R\) is finite-dimensional over \(k\). Set
\(P=D_kR\) and \(I=\ker q=\operatorname{Ann}_S P\). Suppose that

\[
0\longrightarrow E\xrightarrow{\iota}F=S e_1\oplus S e_2
 \xrightarrow{\epsilon}P\longrightarrow0
\tag{CM.2}
\]

is exact. We identify \(E\) with \(\ker\epsilon\subseteq F\)
through \(\iota\). Since \(I\) annihilates \(P\), the vectors
\(fe_1,fe_2\) lie in \(E\) for every \(f\in I\).
Let \(B\) be a commutative \(S\)-algebra, with its given structure
map \(\theta:S\to B\), and let \(\phi:E\to B\) be any \(S\)-linear map.
Then, for every \(f,g\in I\),

\[
\phi(fe_1)\phi(ge_2)-\phi(fe_2)\phi(ge_1)=0
\quad\text{in }B.
\tag{CM.3}
\]

\end{theorem}

We prove the theorem by establishing the symmetric-kernel statement for
the two-row presentation (CM.2). Two different interchange signs enter
that argument. We fix both explicitly.

\subsubsection*{The diagonal complex and its interchange}

For \(S\)-modules \(M,N\), put \(W=M\otimes_k N\) and

\[
\Delta_i(m\otimes n)=x_i m\otimes n-m\otimes x_i n.
\]

The diagonal Koszul complex \(C_\bullet(M,N)\) has terms

\[
0\longrightarrow W\xrightarrow{d_3}W^3
 \xrightarrow{d_2}W^3\xrightarrow{d_1}W\longrightarrow0,
\tag{CM.4}
\]

where the degree-two coordinate order is \(01,02,12\), and

\[
\begin{aligned}
d_1(v_0,v_1,v_2)&=\Delta_0v_0+\Delta_1v_1+\Delta_2v_2,\\
d_2(w_{01},w_{02},w_{12})
 &=(-\Delta_1w_{01}-\Delta_2w_{02},
       \Delta_0w_{01}-\Delta_2w_{12},
       \Delta_0w_{02}+\Delta_1w_{12}),\\
d_3(w)&=(\Delta_2w,-\Delta_1w,\Delta_0w).
\end{aligned}
\tag{CM.5}
\]

This complex computes \(\operatorname{Tor}^S_\bullet(M,N)\). One
construction is the Koszul resolution of the diagonal in
\(S\otimes_k S\), on the regular sequence
\(x_i\otimes1-1\otimes x_i\). Equivalently, the free \(S\)-module
\(S\otimes_k M\) has the three commuting displacement operators
\(x_i\otimes1-1\otimes x_i|_M\). A displacement in one variable is
injective, since the highest polynomial coefficient of its value equals
the highest coefficient of its input. Its cokernel is evaluation at
the corresponding operator on \(M\). Commutativity permits repeating
this argument in the other two variables. Thus the three displacements
form a regular sequence on this free module and their Koszul complex
is a free resolution of \(M\). Tensoring it with \(N\), using commutativity
of \(S\), gives (CM.4). 

When \(M=N\), let \(\tau\) denote ordinary interchange of the two tensor
coefficients. Since \(\Delta_i\tau=-\tau\Delta_i\), the chain
interchange is

\[
J_i=(-1)^i\tau\quad\text{in degree }i.
\tag{CM.6}
\]

It is the derived interchange: exchanging the two diagonal variables
changes each Koszul generator to its negative. We use \(+\) and \(-\)
for the eigenspaces of this chain interchange on homology.

For the cyclic module \(R=S/I\), the long exact Tor sequence of
\(0\to I\to S\to R\to0\) gives

\[
\operatorname{Tor}^S_1(R,R)\cong I\otimes_S R\cong I/I^2.
\tag{CM.7}
\]

The interchange on this group is negative. To check the sign, choose a
free resolution \(Q_\bullet\to R\) with \(Q_0=S\). For \(f\in I\),
choose \(a_f\in Q_1\) with \(d a_f=f\). In the total complex of
\(Q_\bullet\otimes_S Q_\bullet\), the cycle

\[
a_f\otimes1-1\otimes a_f
\]

represents the conormal class of \(f\), up to the single global sign
coming from the choice of augmentation. Graded interchange negates this
cycle. These classes generate (CM.7), without a regular-sequence
assumption on \(I\). Consequently

\[
H_1 C_\bullet(R,R)^+=0.
\tag{CM.8}
\]

\subsubsection*{Finite duality in dimension three}

The evaluation pairing

\[
\langle p\otimes p',r\otimes r'\rangle=p(r)p'(r')
\]

is perfect between \(P\otimes_k P\) and \(R\otimes_k R\).
For the action (CM.1), the displacement operators on these two spaces
are adjoint. Combining evaluation with exterior multiplication in
\(k^3\) gives a perfect pairing of complementary chain degrees.
In the degrees used here it is

\[
\langle w,v\rangle_2
 =\langle w_{01},v_2\rangle
  -\langle w_{02},v_1\rangle
  +\langle w_{12},v_0\rangle.
\tag{CM.9}
\]

The formulas (CM.5) give the adjoint identities

\[
\langle d_3u,v\rangle_2=\langle u,d_1v\rangle_0,
\qquad
\langle w,d_2z\rangle_2=-\langle d_2w,z\rangle_1,
\tag{CM.10}
\]

where the degree-one pairing is also defined by exterior multiplication
into the ordered volume element of the Koszul generator space \(k^3\).
Thus cycles annihilate boundaries. Perfectness on the finite chain
spaces, followed by taking annihilators, shows that the induced pairing

\[
H_2 C_\bullet(P,P)\;\times\;H_1 C_\bullet(R,R)\longrightarrow k
\tag{CM.11}
\]

is perfect. This pairing follows from finite-dimensional duality of the complexes.

Simultaneously interchanging both tensor coefficients preserves
evaluation. However the chain interchanges in degrees two and one
have opposite signs. In particular

\[
\langle J_2w,J_1v\rangle_2=-\langle w,v\rangle_2.
\tag{CM.12}
\]

If \(J_2[w]=-[w]\), then (CM.8) and \(J_1[v]=-[v]\) imply, by
(CM.12), that its pairing with every degree-one class is its own
negative. Since \(2\) is invertible, every such pairing is zero.
Perfectness of (CM.11) therefore proves

\[
\operatorname{Tor}^S_2(P,P)^-=0.
\tag{CM.13}
\]

\subsubsection*{Connecting maps and the symmetric kernel}

Flatness of \(F\) in (CM.2) gives natural identifications

\[
\begin{aligned}
\ker[E\otimes_S E\longrightarrow F\otimes_S F]
 &\cong\operatorname{Tor}^S_1(P,E)\\
 &\cong\operatorname{Tor}^S_2(P,P).
\end{aligned}
\tag{CM.14}
\]

For the first line, tensor (CM.2) with \(E\), and then use the
injectivity of \(F\otimes_S E\to F\otimes_S F\). For the second,
tensor the same sequence with \(P\) and use the vanishing of positive
Tor with \(F\). 

Ordinary interchange on the kernel in (CM.14) corresponds to the
negative of derived interchange on its right-hand side. Here is a
representative check compatible with (CM.5). Choose one \(k\)-linear
section \(\sigma:P\to F\) of \(\epsilon\), and define the deviations

\[
\delta_i(p)=x_i\sigma(p)-\sigma(x_i p)\in E.
\]

For a degree-two cycle \(w=(w_{01},w_{02},w_{12})\) in
\(C_\bullet(P,P)\), the composite connecting map is represented, in
\(E\otimes_S E\), by the image of

\[
\Gamma(w)=\sum_{i<j}
 (\delta_j\otimes\delta_i-\delta_i\otimes\delta_j)(w_{ij})
 \quad\text{in }E\otimes_k E.
\tag{CM.15}
\]

Indeed the first connecting map inserts \(\sigma\) in the first
factor and applies the differential. Projection onto \(E\) replaces
the \(i\)-th displacement by \(\delta_i\). The second inserts
\(\sigma\) in the other factor; its displacement contributes
\(-\delta_i\). Substitution into (CM.5) gives (CM.15). The resulting
class in \(E\otimes_S E\) is independent of the section and of the
cycle representative: these are the two connecting maps in (CM.14),
and a degree-three boundary maps to a balancing relation. The long
exact sequences used in (CM.14) show that this formula represents their isomorphism onto
the indicated kernel.

Directly from its two terms,

\[
\Gamma(\tau w)=-\tau\Gamma(w).
\tag{CM.16}
\]

Since \(J_2=\tau\), the ordinary symmetric part of the kernel in
(CM.14) is the minus part in (CM.13), and is zero. We have proved
the following two-row statement:

\[
(E\otimes_S E)^{\tau=1}\longrightarrow
 (F\otimes_S F)^{\tau=1}\quad\text{is injective}.
\tag{CM.17}
\]

Equivalently, averaging by \((1+\tau)/2\) gives injectivity of the
ordinary map \(\operatorname{Sym}^2_S E\to\operatorname{Sym}^2_S F\)
for (CM.2). Both signs are needed: the three-dimensional pairing
reverses the derived parity, while the two connecting maps reverse
the relation between that parity and ordinary interchange.

\begin{proof}[Proof of Theorem~\ref{thm:minors}] The four-term tensor

\[
z=(fe_1)\otimes(ge_2)-(fe_2)\otimes(ge_1)
  +(ge_2)\otimes(fe_1)-(ge_1)\otimes(fe_2)
\tag{CM.18}
\]

belongs to \(E\otimes_S E\) and is fixed by ordinary interchange.
Its image in \(F\otimes_S F\) is zero: balancing both scalars gives
\(fg(e_1\otimes e_2-e_2\otimes e_1+e_2\otimes e_1-e_1\otimes e_2)\).
By (CM.17), \(z=0\). Applying \(\phi\otimes\phi\) and multiplication
in \(B\) gives twice the left-hand side of (CM.3). Division by
\(2\in k^\times\) proves the identity.\end{proof}

\subsection{Curvilinear extensions}

For \(q\ge1\), let \(Q_q=k[t]/(t^q)\), and let

\[
\tau_q:Q_q\longrightarrow k,
\qquad \tau_q(a)=[t^{q-1}]a.
\]

The map

\[
\kappa_q:Q_q\longrightarrow D_kQ_q,
\qquad \kappa_q(a)(b)=\tau_q(ab)
\tag{CE.1}
\]

is an isomorphism. For example, if the lowest nonzero coefficient
of \(a\) has degree \(r\), multiplication by \(t^{q-1-r}\) detects
it under \(\tau_q\). Thus the multiplication pairing is
nondegenerate, and equality of finite dimensions proves (CE.1).
The isomorphism is \(S\)-linear for any specified \(S\)-algebra
structure on \(Q_q\).

\begin{theorem}[Curvilinear extension bound]\label{thm:extension} Let \(R=S/I\) be a nonzero finite local \(k\)-algebra
with residue field \(k\), and suppose its socle has dimension exactly
two. Give \(Q_q\), \(q\ge1\), a quotient \(S\)-algebra structure with
annihilator \(J\). Suppose the finite \(S\)-module \(M\)
fits into an exact sequence

\[
0\longrightarrow R\xrightarrow{i}M\xrightarrow{p}Q_q
 \longrightarrow0,
\qquad I\subseteq J.
\tag{CE.2}
\]

Then its image algebra satisfies

\[
\dim_k S/\operatorname{Ann}_S M\le\dim_k M.
\tag{CE.3}
\]

\end{theorem}

\begin{proof} The canonical module \(P=D_kR\) has exactly two minimal
generators: its top is dual to the socle of \(R\). Nakayama therefore
gives a surjection \(\epsilon:S^2\twoheadrightarrow P\). Use the
presentation (CM.2).

Put \(X=D_kM\). Dualizing (CE.2) and using the isomorphism
(CE.1) gives the exact sequence

\[
0\longrightarrow Q_q\xrightarrow{j=p^*\kappa_q}X
 \xrightarrow{d=i^*}P\longrightarrow0.
\tag{CE.4}
\]

Choose \(x_1,x_2\in X\) with \(d(x_i)=\epsilon(e_i)\), and let
\(\ell:S^2\to X\) send \(e_i\) to \(x_i\). For \(e\in E\),
\(d\ell(e)=0\). Consequently there is a unique \(S\)-linear
map \(\phi:E\to Q_q\) satisfying

\[
j\phi(e)=\ell(e).
\tag{CE.5}
\]

Surjectivity of \(\epsilon\) and exactness of (CE.4) imply

\[
X=j(Q_q)+\ell(S^2).
\tag{CE.6}
\]

Let \(L=\operatorname{Ann}_S X\). The quotient \(X\twoheadrightarrow P\)
implies \(L\subseteq I\). If \(f\in I\), then \(fX\subseteq j(Q_q)\),
and the nesting \(I\subseteq J\) says that \(f\) kills this kernel.
Define

\[
e_\phi:I\longrightarrow Q_q^2,
\qquad
e_\phi(f)=(\phi(fe_1),\phi(fe_2)).
\tag{CE.7}
\]

By (CE.5), \(f x_i=j\phi(fe_i)\). Thus \(e_\phi(f)=0\) implies
that \(f\) kills both chosen lifts. It also kills \(j(Q_q)\), so
(CE.6) gives \(fX=0\). The converse follows by evaluating on the
two lifts and using injectivity of \(j\). We have proved the exact
identity

\[
\ker e_\phi=L,
\qquad \operatorname{im}e_\phi\cong I/L.
\tag{CE.8}
\]

Write \(V_\phi=\operatorname{im}e_\phi\subset Q_q^2\). Theorem~\ref{thm:minors}
applied to the same \(\epsilon\) and the same \(\phi\) says that
all determinant pairings of its vectors vanish. Consider the scalar
alternating form

\[
\Omega((a,b),(c,d))=\tau_q(ad-bc).
\tag{CE.9}
\]

It is nondegenerate: pairing \((a,b)\) with every \((0,d)\) and
every \((c,0)\) detects \(a\) and \(b\), respectively, by (CE.1).
The subspace \(V_\phi\) is isotropic. In a \(2q\)-dimensional space
with a nondegenerate alternating form,

\[
\dim_k V_\phi^\perp=2q-\dim_k V_\phi.
\]

Since \(V_\phi\subseteq V_\phi^\perp\), it follows that

\[
\dim_k V_\phi\le q.
\tag{CE.10}
\]

Finally, (CE.8) and the exact sequence $0\to I/L\to S/L\to R\to0$ give

\[
\dim_k S/L=\dim_k R+\dim_k V_\phi
 \le\dim_k R+q=\dim_k M.
\tag{CE.11}
\]

Finite duality separates vectors, so (CM.1) gives
\(\operatorname{Ann}_S D_kM=\operatorname{Ann}_S M\). This proves
(CE.3). The map \(S\to\operatorname{End}_k(M)\) has exactly this
kernel, so $S/L$ is its image algebra.\end{proof}

The homological background is the Koszul resolution of the diagonal,
the long exact Tor sequence and graded tensor interchange; see
\cite[Tags 062D, 00LY and 0FNG]{Stacks}.

\section{A two-generated ideal quotient}\label{sec:ideal}

Let $k$ be any field. All algebras in this section are commutative and
unital, and lengths mean dimensions over $k$.

\begin{lemma}[Ideal-quotient bound]\label{lem:ideal} Let $S=k[x,y,z]$, let $P=(x,y)$, and let $N$ be an ideal of
$S$. Set

\[
 M=(P+N)/N\simeq P/(P\cap N).
\]

Suppose that $M$ has finite length and that the actions of $x$ and $y$ on
$M$ are nilpotent. Then

\[
 \ell\bigl(S/(N:P)\bigr)\leq\ell(M).
 \tag{SIQ}
\]

\end{lemma}
The action of $z$ may be arbitrary. If $N\subseteq P$, the right side is $\ell(P/N)$.

\begin{proof} Put $A=S/(N:P)$. The equality
$\operatorname{Ann}_S M=(N:P)$ makes the action of $A$ on $M$ faithful,
so $A$ is finite dimensional. Write $\bar x,\bar y,\bar z$ for the images
of the coordinates in $A$, put $I=(\bar x,\bar y)A$, and set

\[
 W=\{m\in M:xm=ym=0\},\qquad \kappa=\dim_k W.
\]

The map induced by $S/N\longrightarrow S/(N:P)$ restricts to a map
$M\longrightarrow A$ whose image is exactly $I$. Its kernel consists
of the classes of $p\in P$ for which $pP\subseteq N$, hence is exactly
$W$. Consequently

\[
 \ell(M)=\ell(I)+\kappa.
 \tag{SIQ.1}
\]

We claim that $\ell(A/I)\leq\kappa$. The case $M=0$ is immediate, so
assume $M\ne0$. Let $B=k[\bar x,\bar y]\subseteq A$. Since the action
is faithful and $\bar x,\bar y$ are commuting nilpotents, $B$ is a finite
local algebra with nilpotent maximal ideal $(\bar x,\bar y)B$ and residue
field $k$. Write $D M=\operatorname{Hom}_k(M,k)$, with its positive dual
$B$-action. The annihilator pairing identifies

\[
 D M/(\bar x,\bar y)D M\simeq D W.
\]

Finite Nakayama therefore gives $\kappa$ generators of $D M$ over $B$.
Multiplication by $\bar z$ is $B$-linear. The determinant trick applied
to these generators gives a monic polynomial

\[
 p(t)\in B[t],\qquad \deg p\leq\kappa,
\]

which annihilates this endomorphism of $D M$. Positive finite duality
preserves the annihilator, so faithfulness implies $p(\bar z)=0$ in $A$.

Modulo $I$, every element of $B$ is a scalar. The image of $p$ is thus
a monic polynomial in $k[t]$ of the same degree, annihilating the image
of $\bar z$ in $A/I$. Since $A/I$ is generated by that one image,
division by the monic relation gives $\ell(A/I)\leq\kappa$.
Combining this inequality with (SIQ.1) yields

\[
 \ell(A)=\ell(I)+\ell(A/I)\leq\ell(I)+\kappa=\ell(M).
\]
\end{proof}

\begin{corollary}\label{cor:primitive} Let $M$ be an $S$-module that is finite-dimensional over $k$.
Suppose that $M$ is generated by $u,v$, that $xu+yv=0$, and that
$x,y$ act nilpotently. Then $\ell(S/\operatorname{Ann}_S M)\leq\ell(M)$.

\end{corollary}

\begin{proof}
The presentation of the polynomial ideal $(x,y)$ has
one relation $(-y,x)$. The assignments $x\mapsto v$, $y\mapsto-u$
respect that relation and define a surjection $(x,y)\twoheadrightarrow M$.
Its kernel is an ideal $N\subseteq(x,y)$, so Lemma~\ref{lem:ideal} applies.\end{proof}

\section{Changing generators and passing to the global algebra}\label{sec:global}

We first record an elementary rank-specialization lemma.

\begin{lemma}\label{lem:pencil}
Let $k$ be infinite, let $M$ be finite-dimensional, and let
$T,U\in\operatorname{End}_k(M)$. For every nonzero $g\in k[X]$,
there is a scalar $\lambda\in k$ such that
\[
 g(\lambda)\ne0,\qquad
 \dim_k\ker(T+\lambda U)\leq\dim_k\ker T.
\]
\end{lemma}

\begin{proof}
Choose a nonzero minor of $T$ of order $\operatorname{rank}T$.
The corresponding minor of $T+XU$ is a polynomial nonzero at zero.
Its product with $g$ is nonzero, so it does not vanish on all of $k$.
At a point where the product is nonzero, the rank is at least that
of $T$. If $T=0$, use the empty minor.
\end{proof}

\begin{lemma}\label{lem:contained}
Let $k$ be infinite of characteristic zero.
Let $R$ be a finite-dimensional commutative augmented $k$-algebra
with nilpotent augmentation ideal $\mathfrak m$, and let $M$
be a finite faithful $R$-module. Suppose $a,b,c\in\mathfrak m$
generate $R$ as a $k$-algebra. If an element $s\in\mathfrak m$
acts on $M$ with kernel dimension at most four, then
\[
 \dim_k R\leq\dim_k M.
\]
\end{lemma}

\begin{proof}
The classes of $a,b,c$ span $\mathfrak m/\mathfrak m^2$. Write
\[
 s\equiv\alpha a+\beta b+\gamma c\pmod{\mathfrak m^2}.
\]
For $\lambda\ne-\alpha$, the classes of $s+\lambda a,b,c$
still span this quotient. Nilpotence of $\mathfrak m$ then gives
\[
 k[s+\lambda a,b,c]=R.
\]
Indeed, iterating the spanning relation through the powers of
$\mathfrak m$ expresses every element of $R$ as a polynomial in
the three elements. Only spanning of the cotangent space is used.

Apply Lemma~\ref{lem:pencil} to the actions of $s,a$, with
$g(X)=X+\alpha$. The resulting generators $s+\lambda a,b,c$
are commuting nilpotents, and the first has kernel dimension at
most four. Theorem~\ref{thm:local} bounds their image algebra by
$\dim_k M$. Faithfulness identifies that image with $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The zero-dimensional case is immediate. Decompose $V$ into the
nonzero simultaneous generalized eigenspaces of $A,B,C$:
\[
 V=\bigoplus_i V_i.
\]
Let $R=\C[A,B,C]$ and let $R_i$ be its image on $V_i$.
Subtracting the three joint eigenvalues gives commuting nilpotent
generators of $R_i$. Thus $R_i$ is a local augmented complex
algebra with nilpotent augmentation ideal and residue field $\C$.

Choose a four-regular $T\in R$, and write $T_i$ for its restriction
to $V_i$. If $\epsilon_i:R_i\to\C$ is the augmentation, put
\[
 \tau_i=\epsilon_i(T_i),\qquad s_i=T_i-\tau_i I.
\]
The element $s_i$ lies in the augmentation ideal, and inclusion
of $V_i$ in $V$ induces an injection
\[
 \ker(s_i\mid V_i)\hookrightarrow\ker(T-\tau_i I\mid V).
\]
The space on the right has dimension at most four.
Lemma~\ref{lem:contained} therefore gives
$\dim_{\C}R_i\leq\dim_{\C}V_i$.
Restriction to the summands injects $R$ into $\prod_iR_i$, so
\[
 \dim_{\C}R\leq\sum_i\dim_{\C}R_i
 \leq\sum_i\dim_{\C}V_i=\dim_{\C}V.
\]
\end{proof}

\section{Formal verification}

The Lean companion proves the quantified complex-matrix statement
of Theorem~\ref{thm:main}. It includes the local nilpotent theorem,
the canonical minor identity, the ideal-quotient argument and the
changes of generators and invariant summands used above.

The matrix theorem is recorded as
\begin{quote}
\small\ttfamily
Gerstenhaber.FourBlocks.AlgebraElement.\\
complex\_matrix\_contained\_four\_regular\_bound
\end{quote}
The companion's statement map records the declarations for the
intermediate results. The toolchain is Lean~4.36.0-rc2 with mathlib
revision
\begin{center}
\small\texttt{07977d2921637684e9ecdf70fc1927570233637d}.
\end{center}
Running \texttt{python3 tools/verify.py} checks the source hashes,
compiles the proof, re-elaborates the final source files and audits
the axioms. The dependency audit reports the standard axioms
\begin{center}
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}.
\end{center}

\section*{AI assistance}
GPT-series agents assisted with mathematical exploration, proof
development, Lean formalization and manuscript preparation.
\AuthorResponsibility


\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{3pt}

\bibitem{Bergman13}
G.~M.~Bergman,
\emph{Commuting matrices, and modules over Artinian local rings},
arXiv:1309.0053 (2013).
\url{https://arxiv.org/abs/1309.0053}.

\bibitem{Bergman15}
G.~M.~Bergman,
\emph{Minimal faithful modules over Artinian rings},
Publicacions Matem\`atiques \textbf{59} (2015), 271--300.
\href{https://doi.org/10.5565/PUBLMAT_59215_01}
{doi:10.5565/PUBLMAT\_59215\_01}.

\bibitem{RS18}
J.~Rajchgot and M.~Satriano,
\emph{New classes of examples satisfying the three matrix analog
of Gerstenhaber's theorem},
Journal of Algebra \textbf{516} (2018), 245--270.
\href{https://doi.org/10.1016/j.jalgebra.2018.09.020}
{doi:10.1016/j.jalgebra.2018.09.020}.

\bibitem{HO15}
J.~Holbrook and K.~C.~O'Meara,
\emph{Some thoughts on Gerstenhaber's theorem},
Linear Algebra and its Applications \textbf{466} (2015), 267--295.
\href{https://doi.org/10.1016/j.laa.2014.10.009}
{doi:10.1016/j.laa.2014.10.009}.

\bibitem{SivicII}
K.~\v{S}ivic,
\emph{On varieties of commuting triples II},
Linear Algebra and its Applications \textbf{437} (2012), 461--489.
\href{https://doi.org/10.1016/j.laa.2011.08.014}
{doi:10.1016/j.laa.2011.08.014}.

\bibitem{SivicIII}
K.~\v{S}ivic,
\emph{On varieties of commuting triples III},
Linear Algebra and its Applications \textbf{437} (2012), 393--460.
\href{https://doi.org/10.1016/j.laa.2011.08.015}
{doi:10.1016/j.laa.2011.08.015}.

\bibitem{LSZ26}
C.~Luo, X.~Song and Y.~Zeng,
\emph{Linear bound for commuting matrix algebra II},
arXiv:2611.11550 (2026).
\url{https://arxiv.org/abs/2611.11550}.

\bibitem{LV20}
B.~Llopis Vidal,
\emph{Scheme of pairs of matrices with vanishing commutator},
Reports@SCM \textbf{5} (2020), 23--32.
\href{https://doi.org/10.2436/20.2002.02.20}
{doi:10.2436/20.2002.02.20}.
\url{https://publicacions.iec.cat/repository/pdf/00000297/00000049.pdf}.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project}, Tags 062D, 00LY and 0FNG.
\url{https://stacks.math.columbia.edu}.

\end{thebibliography}
\end{document}